\documentclass[a4paper,10pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
 \usepackage{amssymb}
\usepackage[margin=31mm]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Z}{\mathbf Z}
\newcommand{\Q}{\mathbf Q}

\newcommand{\Sp}{\operatorname{Spec}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\diag}{\operatorname{diag}}
\title{Semilocal models for cyclotomic difference lattices}
\author{Lucas Duchet--Annez}
\thanks{ORCID: \href{https://orcid.org/0009-0000-3038-308X}{0009-0000-3038-308X}.}
\begin{document}
\begin{abstract}
We construct two semilocal models of an explicit rank-two cyclotomic difference system. Their one-variable lattices agree on every native axis, including its marked thickenings. The ordered extension has an unavoidable own-step pole at a higher mark, even on the generic fibre. A different extension, built by simultaneous rational jet interpolation, is free at triple collisions, removes the higher own-step poles away from opposite marks, and retains exact nonzero transverse pole orders. The construction uses a smaller generic function algebra and faithful transverse chart maps; neither feature is available for the full algebra of rational Taylor series on the native disks.
\end{abstract}
\maketitle
\tableofcontents

\section{Setup and scope}
Fix \(S=\{5,13,17\}\). For \(i\in S\) let
\[
 h_i(T)=(1+T)^i-1,\quad v_i(T)=h_i(T)/T,\quad
 \ell_i(T)=\log(1+T)/T,\quad c_i=i^{-2}-1 .
\]
Use \(U(b)=1+bE_{12}\), \(L_-(b)=1+bE_{21}\), and put
\[
 M_i=U(v_i^{-2}-1)L_-((v_i-i)(v_i-1)),\qquad C_i=U(c_i).
\]
The native step operates by \(M_i\) with pullback by \(h_i\). We also attach an auxiliary variable \(r_i\) at \(T=r_i=0\), with substitution \(g_i(r)=r(i+(i-1)r)\) and step \(U(c_i(1+r_i))\). The point \(r_i=-1\) is fixed and its step is the identity. To take a native axis, specialize the other slots to those points.

For a prime \(p\in S\), choose compatible algebraic constants \(\pi_{p,1}^{p-1}=p\), \(\pi_{p,n+1}^p=\pi_{p,n}\). Let \(K\) be the field generated by these constants for every \(p,n\), with a fixed embedding in \(\mathbf C_p\) for each \(p\). Write \(O_p\) for the integers of the closure of its image. The base is the localization of \(\Z\) at the complement of the union of the three prime ideals in \(S\). All chart algebras and models below retain these choices. If an invertible ideal \(\mathcal I\) has local equations \(d,d'\) at two endpoints, a two-ended bound of two means that multiplying a comparison and its inverse by \(d^2(d')^2\) makes them regular, as maps of the indicated lattices.

The assertion is about explicit difference modules in prescribed generic function algebras, not a construction of global shtukas or a geometric product of arithmetic Galois groups. The logarithm and its cyclotomic zeros are classical \cite{Berger,Lazard}; ordinary formal gluing is an input \cite{BL}. The contribution is the two integral extensions of the \emph{same} native data, their different higher-mark behavior, and the interpolation preserving those data while making the collision module free. The earlier hypergeometric model \cite{Hyper} already treats cyclotomic pole clearing and a shared-frame commutation obstruction; it uses different matrices. The cyclotomic divisors and modifications of \cite{Leblanc} are constructed in a Witt-ring model, not the semilocal completion diagram used here.

\section{The native chain and the first marked step}
Fix \(p\) and omit its index. Write \(t_n=1/((p-1)p^{n-1})\). The classical Eisenstein equation \(\Phi_{p^n}(1+T)=0\) gives \(v_p(T)=t_n\) at the primitive level \(n\). The roots are simple zeros of \(\ell=\ell_p\). They specialize to the closed point of \(\Z_p[[T]]\); any nonzero local equation there has only finitely many zeros in the open unit disk by Weierstrass preparation. The same obstruction applies on a noetherian proper modification isomorphic on the algebraic generic fibre: its Cartier divisor restricts to a closed subset in the one-dimensional noetherian generic scheme, and cannot have infinitely many distinct closed points as components. We use a non-quasi-compact chain instead.

Use the initial disk \(T=\pi_{p,1}X\) and for \(n\ge1\) the annulus \(t_{n+1}\le v_p(T)\le t_n\), with ring \(O_p\langle X,Y\rangle/(XY-\pi_{p,n}/\pi_{p,n+1})\), \(X=T/\pi_{p,n+1}\), \(Y=\pi_{p,n}/T\). Glue consecutive charts along their common boundary circle. Write \(W_n\) for the chart rings, including the attached closed auxiliary disk in \(W_0\) by fibre product over \(O_p\) at zero. Put
\[
 d_0=\ell,\qquad d_n=p^n T^{-(p^n-1)}\ell \quad(n\ge1),
\]
with value \(1\) on the auxiliary component of \(W_0\). To check integrality, the Gauss valuation of \(\ell\) at radius parameter \(t\) is the minimum of \((p^j-1)t-j\), \(j\ge0\), since for each denominator valuation the least exponent gives the lowest value. On the interior of the \(n\)-th annulus the \(n\)-th term uniquely minimizes, and adjacent terms tie at the circles. Thus the displayed series are integral in the two endpoint coordinates, converge as restricted Laurent expansions, and are units at the nodes. Consecutive equations have ratio \(p/T^{(p-1)p^{n-1}}\), an integral unit at the common circle. Their reductions there are, up to a monomial unit, \(1+(T/\pi_{p,n})^{(p-1)p^{n-1}}\). In particular there are \(p-1\) \emph{distinct simple} reduced roots on the first circle and the multiplicity at each root on circle \(n\) is \(p^{n-1}\). The ideal of the equations is invertible with no vertical component.

The map \(h\) sends each annulus to its predecessor and preserves the initial disk, by the binomial formula; beyond the first annulus \(h/T^p\) is an integral unit. The identity \(\ell(h)=p\ell/v\) gives \(d_{n-1}(h)/d_n=(T^p/h)^{p^{n-1}}\) for \(n\ge2\). On the initial disk the first-level equation is \(x=v/p\); on the first annulus it is \(v/T^{p-1}\). Consequently pullback of the total ideal removes precisely the first level. This comparison concerns ideals rather than using a global division by \(p\).

There is a unique rational formal matrix \(H(0)=1\) solving \(M H(h)=H C\) with \(C=C_p\). Coefficient induction uses \(1-p^m\operatorname{Ad} C\), which is invertible for \(m>0\) because \(\operatorname{Ad} C\) is unipotent. The determinant is \(1\), by the same coefficient uniqueness applied to \(\det H(h)=\det H\). To see convergence near zero, use \(D=\diag(p^{-1},p)\), \(C'=D^{-1}CD=U(1-p^2)\), and a sufficiently small scaled disk, for example \(T=p^2Z\). The coefficients of \(D^{-1}M(p^2Z)D\) and \(h(p^2Z)/p^2\) are integral. The operator \(1-p^m\operatorname{Ad} C'\) has integral inverse given by its geometric series. The resulting bounded coefficient solution converges on every smaller disk. On any compact subdisk of the open unit disk the iterates of \(h\) enter such a small disk uniformly, since \(|h(T)|\le \max(p^{-1}|T|,|T|^p)\). Iterating the functional equation extends \(H\) and \(H^{-1}\) meromorphically to the disk. In each finite iterate product, at a given mark exactly one factor encounters a first-level root, so \(\ell^2H^{\pm1}\) are analytic. Uniqueness identifies their Taylor coefficients with rational numbers. Extend \(H\) by the identity on the auxiliary component.

In horizontal coordinates the native meromorphic lattice is \(H^{-1}W_n[1/p]^2\) and the horizontal step is \(C\) on the active component. Set \(\Lambda=D W_n^2\). The lattice on a finite coefficient chart is
\[
  \mathcal E_p=d_n^{-2}\Lambda\cap H^{-1}W_n[1/p]^2 .
\]
It contains \(d_n^2\Lambda\) by the analytic bounds. Here the intersection is finite over a finite extension DVR, and is the intersection of its height-one localizations: the same fact holds for each of the two free modules over the normal chart and its localization. Annulus charts are normal surfaces by the hypersurface equation and regularity in codimension one; away from the node the intersection is reflexive over a regular surface and so is locally free. At the node \(d_n\) is a unit and the intersection equals \(\Lambda\). Its determinant is standard, as checked at height one. Near the auxiliary node \(d_0\) is a unit and we glue the same lattice by identity. The construction commutes with flat extensions of the finite coefficient DVR and restriction to completed principal opens, by the kernel description of an intersection. Passing the finite projective modules and transition maps to \(O_p\) thus defines \(\mathcal E_p\) there; no noetherian hypothesis on \(O_p\) is used. Both the horizontal generator and its inverse preserve \(\Lambda\). The inclusions \(d_n^2\Lambda\subset\mathcal E_p\subset d_n^{-2}\Lambda\) therefore give the two-ended bound.

\begin{proposition}\label{normal}
At a first-level marked point there are determinant-one bases with \(x^2\Phi=\diag(1,x^4)\) and \(x^2\Phi^{-1}=\diag(x^4,1)\). These statements hold also modulo \(p\) on the ramified chart. A step crossing the first level from circle \(n\) has meromorphic orders \(\pm2p^{n-1}\) in the reduced local parameter; a single native step at a higher level is an isomorphism.
\end{proposition}
\begin{proof}
Over a finite coefficient DVR \(O\) containing the first roots, \(x=v/p\) is a parameter in \(O[[x]]\) at each such point, since \(x\bmod\mathfrak m_O=1+X^{p-1}\) on \(T=\pi_{p,1}X\). Set \(b=(v-p)(v-1)\) and \(q=(b+v^2)/p=1-(p+1)x+2p x^2\), a unit. The matrix \(S_0=D^{-1}H(h)D\) is integral and is the identity modulo \(\mathfrak m_O\): on the first disk the \(j\)-th iterate \(h^j(T)\) for \(j\ge1\) has Gauss valuation at least \(j+1/(p-1)\). At those arguments the conjugated matrices \(D^{-1}MD\) are integral, congruent to \(C'\) and converge uniformly to it. In the iterated equation the last \(D^{-1}H(h^m)D\) tends uniformly to the identity, and all other factors and powers of \(C'\) have norm at most one. This proves the claimed integrality and congruence using the normalized frame near zero.

Near the root the source lattice is \(\Lambda\). Write a vector of \(x^{-2}\Lambda\) as \(x^{-2}CD S_0^{-1}z\) for \(z\in O[[x]]^2\). Applying \(H\) and removing the regular factor \(U(-1)\) gives the two entries
\[
 p^{-2}x^{-4}(qz_1+pz_2),\qquad p^{-1}x^{-2}(bz_1+p^2z_2).
\]
Regularity after inverting \(p\) is equivalent to \(qz_1+pz_2\in x^4O[[x]]\): this ideal is \(p\)-saturated, and the second entry then behaves as required by \(b=pq-v^2\). Thus with \(R_0=S_0^{-1}U(-p/q)\) the target basis is \(CDR_0\diag(x^2,x^{-2})\); the source basis is \(DR_0\). This gives both paired matrices. At later marks \(M\) is regular invertible and the vertical lattice agrees, so the step is an isomorphism by height-one comparison. Pulling back the first crossing replaces \(x\) by \(y=x(h^{n-1}(T))\), of order \(p^{n-1}\) on the reduced circle. In particular multiplying by \(v^2=p^2x^2\) on the initial disk, instead of \(x^2\), changes the reduction and can make it vanish.
\end{proof}

\section{Faithful transverse charts}
On an opposite \(p\)-adic disk the \(i\)-frame is controlled by a different estimate. Write \(H_i=\sum X_mT^m\), let \(d=\ord_{\mathbf F_p^\times}(i)\), \(b=v_p(i^d-1)\), and \(a=\lfloor m/d\rfloor\). Then
\begin{equation}\label{coef}
 v_p(X_m)\ge-3(ba+v_p(a!)).
\end{equation}
Indeed \(M_i\) is coefficientwise integral and the recursion in degree \(m>0\) uses the inverse of \(1-i^m\operatorname{Ad}C_i\). Writing \(\operatorname{Ad}C_i=1+N\), one has \(N^3=0\) by the commuting square-zero operators of left and right multiplication by \(E_{12}\). Thus this inverse loses at most \(3v_p(1-i^m)\). Sum the losses, using \(v_p(i^{dk}-1)=b+v_p(k)\); the bound follows, also for the adjugate. For the ordered pairs
\[
 (p,i)=(5,13),(5,17),(13,5),(13,17),(17,5),(17,13)
\]
the values of \(d\) are \(4,4,4,6,16,4\), and \(b=1\) in each case by direct substitution. The right of \eqref{coef} is bounded below by \(-15m/16\). Therefore the frames converge on \(T=p^2Z_i\). In the \(D=\diag(p^{-1},p)\) basis the only possible first nonidentity term on reduction is in position 21: comparing linear coefficients gives \((X_1)_{21}=-i(i-1)/2\). Thus
\begin{equation}\label{opframe}
 D^{-1}H_i(p^2Z_i)D\equiv L_-(\beta_i Z_i),\qquad
 \beta_i=-i(i-1)/2\pmod{\mathfrak m_{O_p}} .
\end{equation}
Every \(\beta_i\) here is nonzero. The same calculation shows why the larger disk \(T=pZ_i\) does not preserve the \(D\)-lattice on the whole disk: this coefficient incurs two powers of \(p\) under conjugation. The opposite \(\ell_i\) is a unit on the smaller disk by its convergent series, and opposite substitutions preserve the disk and reduce to \(Z_i\mapsto i Z_i\).

Let \(A_i^\circ\) be the subalgebra of \(\Q[[T]]\) generated by \(T,\ell_i\), the entries of \(\ell_i^2H_i^{\pm1}\), and their forward translates. Define
\[
 R=K\otimes_\Q \bigotimes_{i\in S}\big(A_i^\circ\times_\Q\Q[r_i]\big).
\]
The fibre product identifies values at zero; extend \(\ell_i,H_i\) by \(1\) and the identity respectively, and write \(l_i\) for the extended \(\ell_i\), \(t_i=(T,0)\), and \(\rho_i=(0,r_i)\). The ring endomorphisms \(s_i\) act by \(h_i,g_i\) in slot \(i\) and fix all others. Put \(L=\prod_i l_i\). All translates of \(L\) are regular elements, by injectivity of multiplication in the individual factors and flatness over \(\Q\). Use horizontal transports \(U(c_i(1+\rho_i))\), commuting exactly. In the ordered model the horizontal lattice on \(\Sp R\) is \(H^{-1}R^2\), with \(H=H_5H_{13}H_{17}\).

Consider the \(p\)-chart with completed ring
\[
 V_n=W_n\ \widehat\otimes_{O_p}
        \mathop{\widehat\bigotimes}_{i\ne p}
        O_p\langle Z_i,r_i\rangle/(Z_i r_i),\qquad t_i=p^2Z_i.
\]
There are simultaneous restriction maps \(\epsilon_n\) into \(V_n[1/p]\) from \(R\) on the first chart and \(R[1/t_p]\) on the annuli. They are injective: any finite-dimensional rational span of independent one-variable expansions is detected by finitely many coefficient rows of full rank. The ranks survive scalar extension to the completed coefficient field; tensors of the corresponding finite tests detect the multivariable span. This argument uses both branch expansions with the common constant counted once, and Laurent coefficients on the own annulus. It does not assert that restriction into a one-axis quotient is faithful.

Writing \(H=A H_p B'\) in the ordered product, every opposite factor and its inverse preserves \(D V_n^2\) by \eqref{opframe}. The completed ordered lattice is \((B')^{-1}(\mathcal E_p\otimes V_n)\): after inverting \(p\), \(A^{-1}\) is a regular automorphism of the native lattice. It is finite projective and lies between \(d_n^{\pm2}D V_n^2\). The transverse logarithms are units, so \(d_n\) still generates the ideal for \(L\) in this completion.

\begin{proposition}\label{ordered}
In the ordered extension one cannot retain the own-step isomorphism at every higher mark while preserving the ordered generic lattice. At \(p=5\), on circle \(2\) with the \(13\)-disk active and slot \(17\) inactive, the own step has a pole on the characteristic-zero generic chart.
\end{proposition}
\begin{proof}
Put \(y=x(h^{n-1}(T_p))\) at level \(n\), \(\Delta=\diag(y^2,y^{-2})\), and \(\lambda=\sum_{i>p}\beta_i Z_i\). In \(D\) coordinates the transported basis of the ordered lattice reduces meromorphically to \(L_-(-\lambda)U(n)\Delta\). This follows from Proposition~\ref{normal}: the regular factor \(R_0\) reduces to the identity, the first crossing transports by \(U(1)\), and each later native isomorphism adds another \(U(1)\). For \(n>1\) the own step in these bases has reduced expression
\[
 \Delta^{-1}U(-n)L_-(\lambda)U(1)L_-(-\lambda)U(n-1)\Delta .
\]
Its upper entry is \(y^{-4}(-(2n-1)\lambda+n(n-1)\lambda^2)\) by multiplication. At \(p=5,n=2\) this numerator is a nonzero polynomial in \(Z_{13}\). Work on a finite coefficient chart at this level. If the step were regular after inverting \(p\), the upper entry after clearing by \(y^4\) would lie in \(y^4V_n[1/p]\). In the active chart \(y^4V_n\) is saturated for a coefficient uniformizer: \(\bar y\) is regular on the smooth reduced own circle with transverse parameters; reduce a divisibility relation modulo the uniformizer and cancel successively. Hence the cleared numerator would vanish modulo \(\bar y\), which it does not. This use of finite coefficients is legitimate: the frames, all bounds, and the pole test at this level are defined over a finite extension and persist on scalar extension.
\end{proof}

\section{A common flag preserving every native axis}
Let \(P_n(T)=\Phi_{i^n}(1+T)\) in slot \(i\) and \(e_n=(i-1)i^{n-1}\). At a primitive level \(n\) the image of \(\ell_i^2H_i^{-1}\) modulo \(P_n^4\) is a primitive line with second coordinate a unit. In fact, abbreviating the subscript \(i\) and putting \(W=h^{n-1}(T)\), it is generated by
\[
 C^n H(h^n(T))^{-1}
   \binom{1}{-b(W)-v(W)^2/(1-v(W)^2)},\qquad b=(v-i)(v-1).
\]
In the iterated inverse equation the first \(n-1\) matrices on the right are invertible at this mark. For the last inverse \(M(W)^{-1}\), its second column after scaling by \(v(W)^2\) has unit first entry and the scaled matrix has determinant \(v(W)^4\). So it generates the image modulo the fourth power. The ratio \(\ell/v(W)\) is a unit. The displayed generator has second coordinate \(-i\) on the reduced characteristic-zero mark, and its slope (first over second) is a rational class \(q_n\in\Q[T]/P_n^4\): at the final argument \(h^n(T)\), evaluation of \(H^{-1}\) only uses four Taylor coefficients. Its residue is \(nc_i-1/i\). For \(n>1\) the same inverse recurrence gives \(q_n=c_i+q_{n-1}(h)\) modulo \(P_n^4\): the right factor \(M(T)^{-1}\) is regular and invertible and \(P_{n-1}(h)=P_n\).

Let \(a=(5\cdot13\cdot17)^{-4}\). There is a rational Taylor series \(R_i(T)\) with all the jets \(q_n\), analytic on the own open disk and on the two opposite \(p^2\)-disks, with
\begin{equation}\label{basered}
 R_i(0)=0,\qquad p^2R_i(p^2 Z_i)\equiv p^4 aZ_i\pmod p .
\end{equation}
Start with \(aT\), and given \(F\) correct at level \(n\) by \(T^N B_nD_N\), where \(B_n=\prod_{k<n}P_k^4\), and \(D_N\) is the polynomial remainder of \((q_n-F)B_n^{-1}T^{-N}\) modulo \(P_n^4\). At the own prime, passing to Jordan form for multiplication by \(T\) in this fourfold thickening gives a coefficient lower bound \(-N/e_n-C_n\). Indeed the blocks have length four, eigenvalues of valuation \(1/e_n\), and the coefficients \(\binom{-N}{k}\), \(k<4\), are integral. At an opposite \(p\), multiplication by \(T\) and its inverse preserve the integral polynomial lattice because \(P_n(0)=i\) is a unit there, giving a lower bound independent of \(N\). The positive gains \(2N/e_n\) and \(2N\) yield corrections of Gauss valuation at least \(n\) on the respective disks \(v_i(T)\ge2/e_n\) and \(v_p(T)\ge2\). Choose strictly increasing \(N\ge2\). Coefficients stabilize rationally; the own disks exhaust and the opposite disks are fixed, so the corrections converge as required. Jet evaluations commute with convergence on a larger disk containing each fixed mark. The opposite estimates give \eqref{basered}.

Extend \(R_i\) by zero on the auxiliary component. Put \(R_*=\sum_i R_i\) and define on the enlarged generic algebra the horizontal basis
\[
 B_*=U(R_*)\diag(L^2,L^{-2}),\qquad \mathcal L_*=B_*R^2.
\]
To specify the enlargement, adjoin \(R_i\), the entries of
\(G_i=\diag(l_i^{-2},l_i^2)U(-R_i)H_i^{-1}\), and the function
\[
 Q_i=(c_i+R_i(h_i)-R_i)/\ell_i(h_i)^4
\]
on the active component with auxiliary value \(c_i(1+r_i)\), as well as their forward translates. The matrices \(G_i\) are regular with determinant one: only the upper row needs division of a cleared row by \(l_i^4\), and its prescribed jets vanish at every zero to order four. Division can be verified on each smaller closed disk, with finitely many zero factors. The rational Taylor expansion at zero has \(G_i(0)=1\) and \(Q_i(0)=c_i\), so the extensions agree at the attached node. The same cancellation proves regularity of \(Q_i\) using \(q_n=c_i+q_{n-1}\circ h_i\), since the zeros of \(\ell_i(h_i)\) are the higher marks only. On the opposite disks the relevant logarithms are units, so all of these are analytic there as well. In what follows the symbol \(R\) for the common-flag model means this enlarged ring, not an identification of the two affine bases.

On the native \(i\)-axis, \(B_* R^2=H_i^{-1}R^2\) by \(G_i\). This is an equality on the whole axis, including its thickened marks. In a neighborhood where the other marks are units the horizontal lattice is \(U(\sum_{j\ne i}R_j)H_i^{-1}R^2\), since those unit diagonal factors do not alter the lattice. At a triple collision each extended individual lattice prescribes the same slope \(R_*\) modulo its own fourth power. Thus the intersections of the individual modifications in local coordinates are \emph{free}: after the shear \(U(-R_*)\) they are diagonal, and powers of independent coordinate ideals intersect in their product. This last assertion follows by repeated use of regularity of each parameter modulo powers of the others.

For contrast, separately choosing three different lines at a triple collision need not give a free intersection. In a regular local chart with parameters \(x,y,z\), put \(X=x^4,Y=y^4,Z=z^4\). After multiplying by \((xyz)^2\) and choosing residue lines with slopes \(0,\infty,1\), the module consists of \((a,b)\) with \(a\in(X)\), \(b\in(Y)\), \(a-b\in(Z)\). Identifying it with the Koszul syzygies of \((X,-Y,-Z)\) gives a rank-two module needing three generators at the closed point. This is a local algebra test, not a statement that all possible extensions of the native flags have this defect.

The common-flag step in basis \(B_*\) is
\[
 \begin{pmatrix}
  (s_i L/L)^2 & [c_i(1+\rho_i)+s_iR_i-R_i]/(L^2(s_i L)^2)\\
  0 & (L/s_i L)^2
 \end{pmatrix}.
\]
It follows from \(\ell_i=(v_i/i)\ell_i(h_i)\) and the analyticity of \(Q_i\) that a higher own step is an isomorphism where the opposite marks are units. In particular this removes the failure in Proposition~\ref{ordered}, without asserting that an integral change of basis could fix that earlier generic lattice.

\begin{theorem}\label{repair}
On the \(p\)-completed chart the common-flag model has the paired first-root forms of Proposition~\ref{normal}. A higher single own step is an isomorphism. The opposite active \(i\)-step at a generic transverse point of circle \(n\) has reduced orders \((-4p^{n-1},4p^{n-1})\) in the reduced local parameter, even though its restriction to the inactive \(i\)-section is the identity.
\end{theorem}
\begin{proof}
Put \(F_p=\sum_{i\ne p}R_i\). The completed lattice is \(U(F_p)(\mathcal E_p\otimes V_n)\), which becomes the stated common-flag lattice after inverting \(p\) by the identities for \(G_p\). By \eqref{basered} the shear preserves \(D V_n^2\) in both directions. The own shift fixes \(F_p\) and upper unipotents commute, so the normalized own forms are unchanged. In the unsheared \(D\) basis the opposite step is upper unipotent with parameter \(p^2(c_i(1+\rho_i)+s_iF_p-F_p)\). On the active transverse disk this reduces to \(\overline{p^4a}(i-1)Z_i\). The reduced marked basis is \(U(n)\diag(y^2,y^{-2})\) as in Proposition~\ref{ordered}, now without the lower factor. Conjugation therefore puts \(y^{-4}\overline{p^4a}(i-1)Z_i\) in the upper entry. Its numerator is nonzero at the generic transverse point since all distinct pairs in \(S\) have \(p\nmid i-1\). The determinant is one, so the two orders are opposite, and \(\ord(y)=p^{n-1}\). At the inactive section both the parameter and the correction vanish exactly.
\end{proof}

\section{Effective semilocal gluing}
We give the construction for either coefficient algebra; denote it by \(R\). For each \(p\) pull back the completed chart rings by restriction:
\[
 P_0=\epsilon_0^{-1}(V_0)\subset R,\qquad
 P_n=\epsilon_n^{-1}(V_n)\subset R[1/t_p]\quad(n>0).
\]
All rings are flat over the localized integers by torsion-freeness. Finite Gauss bounds show that inverting \(p\) recovers the generic ring indicated on the right. Moreover
\begin{equation}\label{completion}
  P_n/p^kP_n \simeq V_n/p^kV_n
\end{equation}
for every \(k\): dividing by \(p^k\) in the ambient generic ring proves the kernel equality. The scaled own disk or annular coordinates lift, as do the other \(t_i/p^2,\rho_i\). Together with integral constants from \(K\), dense in \(O_p\), they give every restricted expansion modulo \(p^k\). The restriction maps are injective by the coefficient test above, also for the enlarged algebras since their elements are still tensors of the same kinds of analytic functions. Thus the completions are faithful in the sense of injective chart maps, not a claim of faithful flatness.

Two adjacent algebraic charts have the same localization at the indicated circle coordinate \(t_p/\pi_{p,n}\) and its inverse respectively. Both localizations are the preimage of the integral circle ring. To prove this, a function integral on that circle is made bounded at the other endpoint by multiplying by a sufficiently large power of the displayed invertible coordinate there. The function has a finite bound at that other endpoint. The two endpoint bounds give integrality on the closed annulus by its Laurent expansion, coefficientwise in the transverse restricted variables with one uniform bound. On the first disk also clear any denominator in \(t_p\) and use one extra power of \(t_p\) to kill the own auxiliary branch; the disk norm on the remaining branch is the circle norm. In a middle annulus the two circle opens intersect precisely on the generic fibre, since \(XY\) is a constant of positive valuation dividing a power of \(p\). Glue nonadjacent charts along \(\Sp R[1/t_p]\) and the charts for distinct primes along \(\Sp R\). The overlap identifications are identities on these localizations and satisfy the cocycle condition. The three initial disks can equivalently be patched by intersecting their preimage rings in \(R\): inverting the other primes clears the finite norms on all those other disks. Equation \eqref{completion} then gives the prescribed completed cover at each prime.

For \(n\ge2\) invert \(u=h_p(t_p)/t_p^p\) to map from the \(n\)-th chart into the preceding chart. This open contains the special fibre because \(u\) is a unit on the completed annulus, and inverting it removes the only extra generic denominator in substituting \(h_p(t_p)\). At complementary generic points use the original generic map. The initial disk and first annulus map into the initial disk, and the maps agree on overlaps: the pullback of a boundary coordinate at later circles is its \(p\)-th power times the unit \(u\). Opposite substitutions preserve the completed disks, preserve each preimage ring and fix the own overlap coordinates. All substitutions commute on the resulting scheme by their algebraic formulas, or by agreement on the dense generic fibre in these affine target charts.

Apply Beauville--Laszlo gluing \cite{BL} on \(P_n\) along the nonzerodivisor \(p\), using \eqref{completion}. Glue the generic principal ideal \((L)\) to the chart ideal \((d_n)\), and glue the native free generic module to the prescribed finite projective completed lattice via their equality after inverting \(p\). The ideal map is injective by generic injectivity and torsion-freeness, hence gives an invertible ideal. The two endpoint bounds make the cleared maps regular on the completed charts. They agree with the generic maps after inverting \(p\), hence descend as morphisms of finite projectives. Volume and the identities for composition and inverses descend by the same uniqueness. At height one the two-ended bound is a bound on maps with both endpoint ideal factors; it neither forces all elementary orders to be the same nor gives inverse maps on the marked fibres. On the locally ringed inverse limit, with stalks the filtered colimits of the finite stalks, the shifts are automorphisms. Signed comparisons are obtained at a common later index using the inverse of one horizontal transport followed by the other. The middle factors cancel, so the same two-ended bound holds with only the final pair of ideals. Regularity of these ideals persists under the filtered stalk colimits. There is no claim of a noetherian formal scheme structure on that limit.

The smaller generic algebras are essential. In the full one-slot Taylor algebra over \(\Q\), for \(j\ne p\), each \(t_j-p^m\) is a unit: on the \(j\)-active disk its inverse is a convergent geometric series, since \(p\) is a \(j\)-unit; the auxiliary value is \(-p^{-m}\). But every positive-radius opposite disk contains \(t_j=p^m\) for sufficiently large \(m\), making analytic evaluation of that unit impossible. Keeping only the cleared generators and then adjoining the specified interpolation functions avoids these inverses. Conversely using one-axis completions can kill the nonzero function \(1+t_j+\rho_j\); this kernel is avoided by the simultaneous transverse evaluations, not by a general flatness claim.

\medskip
\noindent\textit{Provenance.} This proof synthesis was prepared with AI assistance from the author's research manuscripts. The argument is algebraic and analytic; the finite valuation and matrix identities do not require external computational verification. The results concern the specified models only.

\end{document}